\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=small]{caption}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newcommand{\G}{\mathcal G}\newcommand{\Pp}{\mathcal P}\newcommand{\R}{\mathbb R}\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Hg}{H_{\G}}\newcommand{\Eobs}{E_{\mathrm{obs}}}

\title[Pedro's Dice: a quantum approach]{Pedro's Dice: a quantum approach.\\ Quantum Data Statistics on graphs, spectral Readiness,\\ and the exactly solvable 26-state cube}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\urladdr{https://orcid.org/0000-0002-6540-8993}
\date{28 November 2026}

\begin{document}

\begin{abstract}
A die is usually reduced to six equiprobable outcomes, but a physical cube has 26 resting configurations (6 faces, 12 edges, 8 vertices) joined by a graph, and the question that matters is how ready it is to change what it shows. We answer it with Quantum Data Statistics (QDS) on a graph of states, keeping the canonical objects of QDS: the amplitude $\psi=\sqrt p$, a Hamiltonian with ground state $H\psi=0$, the propagator $G_\tau=\Psi e^{-\tau H}\Psi^{-1}$ and Readiness, the probability of being found in another regime at horizon $\tau$. The graph Hamiltonian is unique given the data and the edge diffusivities, positive semidefinite and unitarily equivalent to a reversible Markov generator. Readiness has the spectral form $R_\tau=\sum_\ell B_\ell(1-e^{-E_\ell\tau})$: a Bernstein function of the horizon whose asymptote is the Gini impurity of the regimes and whose initial slope is the probability flux across regime boundaries; only an observable part of the spectrum, generated by a Krylov subspace of the partition, contributes. Readiness is monotone under refinement of partitions, which gives a multiscale decomposition, bounds for joint regimes and a synchronization covariance that vanishes for separable systems. Reversibility is a likelihood-ratio test with $b_1$ degrees of freedom, the first Betti number of the state graph. The die is solved in closed form: its 26 levels split into six blocks of size at most three, one per irreducible representation of the octahedral group; the slowest modes form a random walk on the octahedron of faces, $E_1=2a/\sqrt m$ and $E_4=3a/\sqrt m$. We prove $nR_\infty\to4$, $\sqrt nR_0'\to8a$, the reciprocity law $E_1E_{\mathrm{obs}}\to2a\min(2a,3b)$ and the gap law $E_6/E_5=2n/3-11/9+O(1/n)$; spectral regime discovery returns the six outcomes, and crisp regimes reach exactly half of the spectral bound.
\end{abstract}

\maketitle

\section{Introduction: the die that is ready to change}
Throw a die and stop it in mid-air. Classical probability assigns it six equiprobable outcomes, or, if one is careful, a distribution over the 26 configurations on which a cube can rest: on a face, balanced on an edge, or poised on a vertex. That distribution answers the question \emph{where is the die likely to be?} It does not answer the question one actually asks while the die is tumbling: \emph{how likely is it to change what it shows within the next instant?} A die known to rest on one of six faces has Shannon entropy $\log6$, the largest possible over the faces, and yet no propensity to change at all. Uncertainty is not readiness to change.

Quantum Data Statistics (QDS) \cite{QDS0,QDSF} was built to answer the second question. A distribution $p$ is lifted to an amplitude $\psi=\sqrt p$; a Hamiltonian $H[p]$ is constructed whose ground state is exactly $\psi$; the propagator generated by $H$ defines the canonical observable
\begin{equation}\label{eq:readiness-intro}
R_\tau(b)=1-\sum_{j\in A_{r(b)}}G_\tau(j\mid b)=\mathbb P\big(r(X_{t+\tau})\ne r(X_t)\mid X_t=b\big),
\end{equation}
\emph{Readiness}: the probability that the system will be found in a different regime after a horizon $\tau$. In QDS Foundations the states are bins of a line and $H$ is a second-difference operator. A die is not a line: its 26 configurations form a graph, faces touching edges and edges touching vertices, with the symmetry of the cube. The die therefore asks for QDS on a graph, and it turns out to be the ideal laboratory for it: every object can be written down, every theorem can be checked to machine precision, and the answers are often surprising.

This paper has four aims.
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
\item \textbf{Preserve the canon.} Every definition of QDS Foundations is kept verbatim; only the spatial operator is generalised, from $-D_2$ to a weighted graph Laplacian (Section~\ref{sec:qdsg}).
\item \textbf{A spectral theory of Readiness.} Readiness is a positive superposition of relaxation modes, and only an \emph{observable} part of the spectrum, selected by the partition, contributes (Sections~\ref{sec:spectral}--\ref{sec:observable}).
\item \textbf{A calculus of partitions and an inference.} Readiness is monotone under refinement, decomposes over scales, bounds joint regimes, measures synchronization, and the whole model is identifiable and falsifiable with a test whose degrees of freedom are topological (Sections~\ref{sec:partitions}--\ref{sec:inference}).
\item \textbf{Solve the die.} The 26-state cube is solved in closed form, its slow dynamics is identified as a random walk on the octahedron of faces, and the dynamics itself discovers the six outcomes (Section~\ref{sec:die}).
\end{enumerate}
The main lesson is general: \emph{the regimes one imposes by design (faces, edges, vertices) are not the regimes the dynamics creates (the six outcomes), and Readiness computed on the designed partition is blind to the slowest reorganization of the system.} The companion paper \cite{QDSstocks} carries the same machinery to markets, where the designed regimes are volatility, direction and dealer positioning.

\paragraph{Notation.} $\G=(\mathcal V,\mathcal E)$ is a finite, undirected, connected graph with $N=|\mathcal V|$; $\Delta_N^\circ$ is the open simplex; for $p\in\Delta_N^\circ$, $\psi=\sqrt p$ and $\Psi=\operatorname{diag}(\psi)$. A partition $\Pp=\{A_1,\dots,A_K\}$ of $\mathcal V$ defines $r(i)$ (the regime of $i$), $P_r=\sum_{i\in A_r}p_i$ and the \emph{regime amplitudes} $u_r=\mathbf 1_{A_r}\odot\psi$. We use column-stochastic conventions: $G(j\mid i)=G_{ji}$, rates $q_{i\to j}=Q_{ji}$.

\section{The QDS-G Hamiltonian}\label{sec:qdsg}
\subsection{Definition}
Let $D=(d_{ij})$ be symmetric with $d_{ii}=0$, $d_{ij}\ge0$ and $d_{ij}>0\iff\{i,j\}\in\mathcal E$: the \emph{diffusivities} of the connections. Write $L_D=\operatorname{diag}(D\mathbf 1)-D$ for the weighted Laplacian.
\begin{definition}[QDS-G Hamiltonian]\label{def:H}
For $p\in\Delta_N^\circ$,
\begin{equation}\label{eq:H}
\Hg[p]=L_D-\operatorname{diag}\Big(\frac{L_D\sqrt p}{\sqrt p}\Big),\qquad
(\Hg)_{ij}=\begin{cases}-d_{ij},&i\ne j,\\[2pt]\displaystyle\sum_{k\ne i}d_{ik}\sqrt{p_k/p_i},&i=j.\end{cases}
\end{equation}
\end{definition}
The potential $V_i=-(L_D\psi)_i/\psi_i$ is the discrete analogue of $D_2\sqrt p/\sqrt p$: it is determined by the data and is not a free parameter. On a path graph with unit diffusivities, \eqref{eq:H} reduces to the canonical one-dimensional Hamiltonian of QDS Foundations up to the factor $\sigma^2/2$.

\subsection{Existence, uniqueness, positivity}
\begin{theorem}[Existence and uniqueness]\label{th:uniq}
Among real symmetric matrices with off-diagonal entries $-d_{ij}$, \eqref{eq:H} is the unique one satisfying $H\sqrt p=0$.
\end{theorem}
\begin{proof}
$(H\psi)_i=H_{ii}\psi_i-\sum_{j\ne i}d_{ij}\psi_j$. Imposing $(H\psi)_i=0$ fixes $H_{ii}=\sum_{j\ne i}d_{ij}\psi_j/\psi_i$, well defined because $\psi_i>0$.
\end{proof}
\begin{theorem}[Ground-state form and positivity]\label{th:pos}
For every $f\in\R^N$,
\begin{equation}\label{eq:dirichlet}
f^{\!T}\Hg f=\sum_{\{i,j\}\in\mathcal E}d_{ij}\,\psi_i\psi_j\Big(\frac{f_i}{\psi_i}-\frac{f_j}{\psi_j}\Big)^{2}.
\end{equation}
Consequently $\Hg\succeq0$ and, $\G$ being connected, $\ker\Hg=\operatorname{span}\{\sqrt p\}$; the spectrum is $0=E_0<E_1\le\dots\le E_{N-1}$.
\end{theorem}
\begin{proof}
$f^{T}Hf=\sum_iH_{ii}f_i^2-2\sum_{i<j}d_{ij}f_if_j=\sum_{i<j}d_{ij}\big(\tfrac{\psi_j}{\psi_i}f_i^2+\tfrac{\psi_i}{\psi_j}f_j^2-2f_if_j\big)$, and the bracket equals $\psi_i\psi_j(f_i/\psi_i-f_j/\psi_j)^2$. Equality to zero forces $f_i/\psi_i=f_j/\psi_j$ on every edge, hence on all of $\mathcal V$.
\end{proof}
Formula \eqref{eq:dirichlet} is the \emph{ground-state representation}: in the variable $g=f/\psi$, $H$ is the Dirichlet form of a random walk with edge conductances $c_{ij}=d_{ij}\sqrt{p_ip_j}$. These conductances, the \emph{stationary edge fluxes}, will reappear in every result below.

\subsection{Stochastic equivalence}
\begin{theorem}[Reversible stochastic equivalence]\label{th:rev}
Let $Q=-\Psi\Hg\Psi^{-1}$. Then $Q_{ij}=q_{j\to i}=d_{ij}\sqrt{p_i/p_j}$ for $i\ne j$, and
\[
\mathbf 1^{T}Q=0,\qquad Qp=0,\qquad p_j\,q_{j\to i}=d_{ij}\sqrt{p_ip_j}=p_i\,q_{i\to j}.
\]
Hence $G_\tau=e^{\tau Q}=\Psi e^{-\tau\Hg}\Psi^{-1}$ is a stochastic propagator with $G_\tau p=p$, $G_\tau\ge0$ entrywise and $G_\tau\to p\mathbf 1^{T}$; the levels $E_\ell$ are relaxation rates.
\end{theorem}
\begin{proof}
Column sums: $\sum_iQ_{ij}=\psi_j^{-1}\big(\sum_{i\ne j}d_{ij}\psi_i-H_{jj}\psi_j\big)=0$ by Theorem~\ref{th:uniq}. $Qp=-\Psi H\psi=0$. Detailed balance follows from the symmetry of $d$. Positivity of $e^{\tau Q}$ holds because $Q$ is a Metzler matrix.
\end{proof}
\begin{corollary}[Identifiability]\label{cor:ident}
The map $(p,D)\mapsto Q$ is injective, with inverse
\begin{equation}\label{eq:inverse}
d_{ij}=\sqrt{q_{j\to i}\,q_{i\to j}},\qquad \frac{p_i}{p_j}=\frac{q_{j\to i}}{q_{i\to j}}\quad(\{i,j\}\in\mathcal E).
\end{equation}
The QDS-G model has $\dim\Theta=|\mathcal E|+N-1$ free parameters.
\end{corollary}

\section{Canonical Readiness and its spectral representation}\label{sec:spectral}
\subsection{Definition on graphs}
For a partition $\Pp$ and horizon $\tau\ge0$ we keep the canonical definitions
\begin{equation}\label{eq:R}
R_\tau(i)=1-\sum_{j\in A_{r(i)}}G_\tau(j\mid i),\qquad \widehat R_\tau=\operatorname{diag}\big(R_\tau(1),\dots,R_\tau(N)\big),\qquad R_\tau(\rho)=\Tr(\rho\widehat R_\tau),
\end{equation}
and the normalised index $\mathcal R_\tau=100\,R_\tau(\rho)/\max_iR_\tau(i)$. Only the diagonal of $\rho$ enters \eqref{eq:R}; for the stationary state we write $\rho_p$ ($\operatorname{diag}\rho_p=p$). Whenever the dependence matters we write $R_\tau(H,p,\Pp)$.

\subsection{The spectral theorem}
Let $\Hg\phi_\ell=E_\ell\phi_\ell$ with an orthonormal eigenbasis, $\phi_0=\psi$, and define the \emph{participation coefficients}
\begin{equation}\label{eq:B}
B_\ell(\Pp)=\sum_{r=1}^K\ip{u_r}{\phi_\ell}^2 .
\end{equation}
For degenerate levels we always sum $B_\ell$ over the eigenspace, which makes every statement basis-independent.
\begin{theorem}[Spectral Readiness]\label{th:spec}
\begin{equation}\label{eq:specR}
R_\tau(\rho_p)=1-\sum_r\ip{u_r}{e^{-\tau\Hg}u_r}=\sum_{\ell\ge1}B_\ell(\Pp)\big(1-e^{-E_\ell\tau}\big),
\qquad B_\ell\ge0,\quad B_0=\sum_rP_r^2,\quad\sum_{\ell\ge0}B_\ell=1.
\end{equation}
\end{theorem}
\begin{proof}
By Theorem~\ref{th:rev}, $p_iG_\tau(j\mid i)=\psi_i\psi_j(e^{-\tau H})_{ji}$. Summing over $i,j\in A_r$ gives $\ip{u_r}{e^{-\tau H}u_r}$, the stationary probability of starting and ending in $A_r$. Expanding in the eigenbasis, $\ip{u_r}{e^{-\tau H}u_r}=\sum_\ell e^{-E_\ell\tau}\ip{u_r}{\phi_\ell}^2$. For $\ell=0$, $\ip{u_r}{\psi}=P_r$. Parseval gives $\sum_\ell B_\ell=\sum_r\|u_r\|^2=\sum_rP_r=1$, and \eqref{eq:specR} follows.
\end{proof}

\subsection{First consequences}
\begin{corollary}\label{cor:first}
Let $R_\infty=\lim_{\tau\to\infty}R_\tau(\rho_p)$ and $R_0'=\partial_\tau R_\tau(\rho_p)|_{\tau=0}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt]
\item \emph{Equilibrium value.} $R_\infty=\sum_{\ell\ge1}B_\ell=1-\sum_rP_r^2=1-e^{-H_2(P)}$: the Gini impurity of the regime distribution ($H_2$ the R\'enyi-2 entropy).
\item \emph{Bernstein property.} $(-1)^{k+1}\partial_\tau^kR_\tau\ge0$ for all $k\ge1$: $R_\tau$ is increasing, concave, and a Bernstein function of the horizon \cite{SSV}.
\item \emph{Spectral sandwich.} $R_\infty(1-e^{-E_1\tau})\le R_\tau\le R_\infty(1-e^{-E_{N-1}\tau})$.
\item \emph{Boundary flux.} 
\begin{equation}\label{eq:flux}
R_0'=\sum_r\ip{u_r}{\Hg u_r}=2\!\!\sum_{\{i,j\}\in\mathcal E,\ r(i)\ne r(j)}\!\! d_{ij}\sqrt{p_ip_j}=2\,\Phi(\Pp),
\end{equation}
twice the stationary probability flux across regime boundaries. Edges internal to a regime do not contribute.
\end{enumerate}
\end{corollary}
\begin{proof}
(i)--(iii) are immediate from \eqref{eq:specR}. For (iv), differentiate \eqref{eq:specR} at $0$ and apply \eqref{eq:dirichlet} with $f=u_r$, for which $f_i/\psi_i=\mathbf 1_{A_r}(i)$: an edge contributes $d_{ij}\psi_i\psi_j$ to $\ip{u_r}{Hu_r}$ exactly when it leaves $A_r$, i.e.\ once for each of the two regimes it joins.
\end{proof}
For a non-stationary diagonal $\rho$ the same differentiation of \eqref{eq:R} gives the \emph{infinitesimal Readiness}
\begin{equation}\label{eq:infR}
\partial_\tau R_\tau(\rho)\big|_{0}=\sum_i\rho_{ii}\sum_{j:\,r(j)\ne r(i)}q_{i\to j},
\end{equation}
the expected instantaneous rate of leaving the present regime. The quantity previously called ``Dynamic Readiness'', $\Tr(\rho\Gamma)$ with $\Gamma$ the total exit rates, coincides with \eqref{eq:infR} only when every transition crosses a regime boundary, and should be called \emph{Instantaneous Transition Intensity}. Similarly, $(\sum_i\sqrt{p_i})^2-1=e^{H_{1/2}(p)}-1$ is an \emph{Effective Statistical Diversity} and $\tfrac12\|\dot p\|_1$ a \emph{Probability Redistribution Speed}; neither is Readiness.

\subsection{Normalised Readiness and the reorganization time}
\begin{definition}
The \emph{normalised Readiness} is $\widetilde R_\tau=R_\tau/R_\infty\in[0,1]$, and the \emph{reorganization time} and \emph{effective reorganization rate} are
\begin{equation}\label{eq:TR}
T_R=\int_0^\infty\big(1-\widetilde R_\tau\big)\,d\tau=\frac{1}{R_\infty}\sum_{\ell\ge1}\frac{B_\ell}{E_\ell},\qquad E_R=\frac1{T_R}.
\end{equation}
\end{definition}
Because $1-\widetilde R_\tau=\sum_{\ell\ge1}w_\ell e^{-E_\ell\tau}$ with $w_\ell=B_\ell/R_\infty$ summing to one, $\widetilde R_\tau$ is the distribution function of a mixture of exponential laws, and $T_R$ is its mean: the expected time at which a regime change ``happens'', in the sense of the reorganization actually achieved.
\begin{theorem}[Green representation and bounds for $T_R$]\label{th:TR}
Let $\Hg^{+}$ be the Moore--Penrose inverse and $\tilde u_r=u_r-P_r\psi$. Then
\begin{equation}\label{eq:green}
T_R=\frac{1}{R_\infty}\sum_r\ip{\tilde u_r}{\Hg^{+}\tilde u_r},
\end{equation}
and, with $\Eobs$ and $E_{\max}^{\rm obs}$ the smallest and largest observable levels (Definition~\ref{def:obs}),
\begin{equation}\label{eq:jensen}
\frac1{E_{\max}^{\rm obs}}\ \le\ \frac{R_\infty}{R_0'}\ \le\ T_R\ \le\ \frac1{\Eobs}.
\end{equation}
\end{theorem}
\begin{proof}
For $\ell\ge1$, $\phi_\ell\perp\psi$, so $\ip{u_r}{\phi_\ell}=\ip{\tilde u_r}{\phi_\ell}$ and $\sum_{\ell\ge1}B_\ell/E_\ell=\sum_r\ip{\tilde u_r}{H^+\tilde u_r}$. In \eqref{eq:jensen}, the outer inequalities hold because $T_R$ averages $1/E_\ell$ over observable levels; the middle one is Jensen's inequality for the convex map $x\mapsto1/x$ under the weights $w_\ell$: $\sum w_\ell E_\ell^{-1}\ge(\sum w_\ell E_\ell)^{-1}=R_\infty/R_0'$.
\end{proof}
\begin{proposition}[Arithmetic and harmonic reorganization rates]\label{prop:means}
Let $\Lambda_R=R_0'/R_\infty=\sum_\ell w_\ell E_\ell$ (weighted arithmetic mean of the observable rates) and $E_R=1/T_R=(\sum_\ell w_\ell/E_\ell)^{-1}$ (weighted harmonic mean). Then
\begin{equation}\label{eq:means}
\Eobs\le E_R\le\Lambda_R\le E_{\max}^{\rm obs},\qquad
\mathcal H_R:=\Lambda_RT_R-1=\sum_{i<j}w_iw_j\frac{(E_i-E_j)^2}{E_iE_j}\ \ge0 .
\end{equation}
\end{proposition}
\begin{proof}
Expand $(\sum_iw_iE_i)(\sum_jw_j/E_j)=\sum_iw_i^2+\sum_{i\ne j}w_iw_jE_i/E_j$ and subtract $1=(\sum w_i)^2$; each unordered pair contributes $w_iw_j(E_i/E_j+E_j/E_i-2)$.
\end{proof}
The \emph{spectral heterogeneity} $\mathcal H_R$ vanishes iff one level carries all observable weight; it measures how many distinct time scales a regime definition mixes. For the die at $n=10$: $\mathcal H_R=0.073$ for $\{C,A,V\}$ but $0.718$ for the six face-basins (Section~\ref{sec:discovery}).

\section{Observable spectrum}\label{sec:observable}
\subsection{Invisible modes and the observable gap}
\begin{definition}\label{def:obs}
A level $E_\ell>0$ is \emph{invisible} for $\Pp$ if $B_\ell(\Pp)=0$, i.e.\ $\ip{u_r}{\phi}=0$ for all $r$ and every $\phi$ in its eigenspace. The \emph{observable gap} is $\Eobs(\Pp)=\min\{E_\ell>0:\ B_\ell(\Pp)>0\}\ge E_1$.
\end{definition}
\begin{theorem}[Observable relaxation]\label{th:obsrel}
The Readiness deficit $\mathcal D_R(\tau)=R_\infty-R_\tau=\sum_{\ell\ge1}B_\ell e^{-E_\ell\tau}$ is completely monotone and
\[
-\lim_{\tau\to\infty}\frac1\tau\log\big(R_\infty-R_\tau\big)=\Eobs(\Pp),\qquad \mathcal D_R(\tau)\sim B_{\rm obs}\,e^{-\Eobs\tau}.
\]
\end{theorem}
Readiness relaxes at the observable gap, not at the spectral gap $E_1$. The global gap governs mixing of the whole state; Readiness only sees the part of the dynamics that crosses the chosen boundaries.

\subsection{The Krylov reduction theorem}
Which modes are visible is decided by a finite-dimensional object.
\begin{theorem}[Krylov reduction]\label{th:krylov}
Let $\mathcal K(\Pp)=\operatorname{span}\{\Hg^ku_r:\ k\ge0,\ 1\le r\le K\}$, the smallest $\Hg$-invariant subspace containing all regime amplitudes. Then:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt]
\item $\psi\in\mathcal K$, and $R_\tau(\rho_p)$ depends on $\Hg$ only through its restriction $H_{\mathcal K}=\Hg|_{\mathcal K}$: if $V$ is an orthonormal basis of $\mathcal K$, then $R_\tau(\rho_p)=1-\sum_r\ip{V^{T}u_r}{e^{-\tau V^{T}\Hg V}V^{T}u_r}$.
\item The observable levels are exactly the nonzero eigenvalues of $H_{\mathcal K}$; every eigenvector in $\mathcal K^{\perp}$ is invisible. In particular the number of observable levels is at most $\dim\mathcal K-1$.
\end{enumerate}
\end{theorem}
\begin{proof}
$\sum_ru_r=\psi$ gives $\psi\in\mathcal K$. Since $H$ is symmetric, $\mathcal K$ and $\mathcal K^\perp$ are both invariant, so $H$ has an eigenbasis adapted to $\mathcal K\oplus\mathcal K^\perp$. Each $u_r\in\mathcal K$ is orthogonal to eigenvectors in $\mathcal K^\perp$, which therefore have $B_\ell=0$; and $e^{-\tau H}u_r=Ve^{-\tau V^THV}V^Tu_r$. Conversely, a nonzero eigenvalue of $H_{\mathcal K}$ with $B_\ell=0$ would have an eigenvector orthogonal to all $u_r$ and hence, by invariance, to all $H^ku_r$, i.e.\ to $\mathcal K$ itself, a contradiction.
\end{proof}
\begin{corollary}[Symmetry and invisibility]\label{cor:sym}
Let $\Gamma$ be a group of permutations of $\mathcal V$ preserving $D$ and $p$ and leaving each regime $A_r$ invariant. Then $\mathcal K(\Pp)\subseteq\operatorname{Fix}(\Gamma)$, $\dim\operatorname{Fix}(\Gamma)$ is the number of $\Gamma$-orbits, and every mode in a non-trivial isotypic component of $\Gamma$ is invisible. Readiness can then be computed exactly on the quotient by orbits.
\end{corollary}
\begin{proof}
Each $u_r$ is $\Gamma$-invariant, and $\operatorname{Fix}(\Gamma)$ is $H$-invariant because the permutation matrices commute with $H$. The basis of normalised orbit indicators spans $\operatorname{Fix}(\Gamma)$.
\end{proof}
Theorem~\ref{th:krylov} turns the question ``which reorganizations does my regime definition see?'' into linear algebra: compute $\mathcal K(\Pp)$. It also explains exactly why symmetric reductions of QDS are not approximations but identities.

\section{A calculus of partitions}\label{sec:partitions}
Readiness is a functional of the partition. Here no reversibility is needed unless stated: let $(X_t)$ be any stationary Markov process on $\mathcal V$ with law $p$, and let $C_\tau(\Pp)=\{r_\Pp(X_t)\ne r_\Pp(X_{t+\tau})\}$, so $R_\tau(\Pp)=\mathbb P(C_\tau(\Pp))$.

\subsection{Refinement monotonicity and multiscale decomposition}
\begin{theorem}[Refinement]\label{th:refine}
If $\mathcal Q$ refines $\Pp$ ($\Pp\preceq\mathcal Q$), then $C_\tau(\Pp)\subseteq C_\tau(\mathcal Q)$ pathwise; hence $R_\tau(\Pp)\le R_\tau(\mathcal Q)$ for every $\tau$ and every initial law.
\end{theorem}
\begin{proof}
States in different coarse regimes are in different fine regimes.
\end{proof}
For a chain $\Pp_0\preceq\Pp_1\preceq\dots\preceq\Pp_L$ with $\Pp_0=\{\mathcal V\}$ we obtain the \emph{Multiscale Readiness Decomposition}
\begin{equation}\label{eq:multiscale}
R_\tau(\Pp_L)=\sum_{k=1}^L\Delta R^{(k)}_\tau,\qquad \Delta R^{(k)}_\tau=R_\tau(\Pp_k)-R_\tau(\Pp_{k-1})=\mathbb P\big(C_\tau(\Pp_k)\setminus C_\tau(\Pp_{k-1})\big)\ge0,
\end{equation}
the probability of reorganizations that are visible at scale $k$ but invisible at all coarser scales.
\begin{theorem}[Silent refinement]\label{th:silent}
In QDS-G, if $\mathcal Q$ refines $\Pp$ and no edge of $\G$ joins two states lying in the same $\Pp$-regime but in different $\mathcal Q$-regimes, then $R_0'(\mathcal Q)=R_0'(\Pp)$. The increment $\Delta R_\tau=R_\tau(\mathcal Q)-R_\tau(\Pp)$ is then $O(\tau^2)$: it is produced entirely by multi-step, slow reorganization.
\end{theorem}
\begin{proof}
By \eqref{eq:flux} both slopes are twice the flux across boundary edges, and the hypothesis says the two sets of boundary edges coincide. The same holds for \eqref{eq:infR} with arbitrary $\rho$.
\end{proof}

\subsection{Joint regimes: bounds and synchronization}
Let $\Pp^{(1)},\dots,\Pp^{(d)}$ be partitions (e.g.\ by volatility, direction, dealer flow) and $\Pp^{\vee}=\bigvee_k\Pp^{(k)}$ their common refinement. Since $C_\tau(\Pp^{\vee})=\bigcup_kC_\tau(\Pp^{(k)})$,
\begin{equation}\label{eq:joint}
\max_kR_\tau(\Pp^{(k)})\ \le\ R_\tau(\Pp^\vee)\ \le\ \min\Big(1,\sum_kR_\tau(\Pp^{(k)})\Big).
\end{equation}
\begin{definition}[Reorganization synchronization]
For two partitions,
\begin{equation}\label{eq:sync}
\mathcal S_\tau(\Pp,\mathcal Q)=R_\tau(\Pp)+R_\tau(\mathcal Q)-R_\tau(\Pp\vee\mathcal Q)-R_\tau(\Pp)R_\tau(\mathcal Q)=\operatorname{Cov}\big(\mathbf 1_{C_\tau(\Pp)},\mathbf 1_{C_\tau(\mathcal Q)}\big).
\end{equation}
\end{definition}
The identity follows from inclusion--exclusion. $\mathcal S_\tau>0$ means that the two kinds of reorganization tend to happen together within the horizon; $\mathcal S_\tau<0$ that one inhibits the other. As $\tau\to\infty$, $\mathcal S_\infty$ is the covariance of the change indicators for two independent draws from $p$: a \emph{static} term that vanishes when the two labels are independent under $p$.
\begin{theorem}[Separability]\label{th:sep}
Let $\G=\G_1\,\square\,\G_2$ be a Cartesian product graph, with diffusivities acting along each factor independently of the other coordinate ($D=D_1\otimes I+I\otimes D_2$) and $p=p_1\otimes p_2$. Then
\begin{equation}\label{eq:kron}
\Hg[p]=H_{\G_1}[p_1]\otimes I+I\otimes H_{\G_2}[p_2],\qquad G_\tau=G^{(1)}_\tau\otimes G^{(2)}_\tau .
\end{equation}
The two coordinates are independent stationary processes; for any partitions $\Pp$ of the first factor and $\mathcal Q$ of the second, $\mathcal S_\tau(\Pp,\mathcal Q)\equiv0$ and $1-R_\tau(\Pp\vee\mathcal Q)=(1-R_\tau(\Pp))(1-R_\tau(\mathcal Q))$.
\end{theorem}
\begin{proof}
$L_D=L_{D_1}\otimes I+I\otimes L_{D_2}$ and $\psi=\psi_1\otimes\psi_2$, so $(L_D\psi)/\psi=(L_{D_1}\psi_1/\psi_1)\otimes\mathbf 1+\mathbf 1\otimes(L_{D_2}\psi_2/\psi_2)$, which gives \eqref{eq:kron}. Kronecker sums exponentiate to Kronecker products, and $\Psi=\Psi_1\otimes\Psi_2$.
\end{proof}
Theorem~\ref{th:sep} provides a null hypothesis: \emph{reorganizations in different dimensions of a system are unsynchronized if and only if nothing couples them}. A non-zero $\mathcal S_\tau$ is evidence of coupling, through the distribution, through cross-diffusivities, or both.

\section{Regime discovery}\label{sec:discovery}
Readiness is computed on a partition. This section asks which partition the dynamics itself proposes.

\subsection{Spectral coordinates and the diffusion distance}
Let $f_\ell=\phi_\ell/\psi$ (componentwise). Then $\sum_ip_if_\ell(i)f_k(i)=\delta_{\ell k}$ and $f_0\equiv1$: the $f_\ell$ are the right eigenfunctions of $Q$, orthonormal in $L^2(p)$. The propagator reads $G_\tau(k\mid i)=p_k\sum_\ell e^{-E_\ell\tau}f_\ell(k)f_\ell(i)$.
\begin{theorem}[Diffusion distance]\label{th:diffdist}
Define $d_\tau^2(i,j)=\sum_k\big[G_\tau(k\mid i)-G_\tau(k\mid j)\big]^2/p_k$, the $L^2(1/p)$ distance between the futures of $i$ and $j$. Then
\begin{equation}\label{eq:diffdist}
d_\tau^2(i,j)=\sum_{\ell\ge1}e^{-2E_\ell\tau}\big[f_\ell(i)-f_\ell(j)\big]^2 .
\end{equation}
\end{theorem}
\begin{proof}
The $\ell=0$ term cancels since $f_0\equiv1$; orthonormality of $\{f_\ell\}$ in $L^2(p)$ removes the cross terms.
\end{proof}
This is the diffusion-map distance \cite{CL06} written in QDS variables. Two states are dynamically close if their futures are; geometrically adjacent states may be dynamically far and conversely. At horizon $\tau$, modes with $E_\ell\tau\gg1$ are erased, so the spectral embedding $z_i^{(K)}=(f_1(i),\dots,f_{K-1}(i))$ is the natural coordinate system for $K$ regimes.

\subsection{How many regimes? Gap ratio, eigenspaces and heat trace}
Three diagnostics are used. (a) The \emph{gap ratio} $\Gamma_K=E_K/E_{K-1}$, with $K^*=\arg\max_K\Gamma_K$. (b) The \emph{degeneracy rule}: a candidate $K$ is admissible only if $E_K>E_{K-1}$, since a degenerate eigenspace has no preferred basis and only its projector $\Pi_E=\sum_{E_\ell=E}\phi_\ell\phi_\ell^T$ is meaningful; cutting through it makes regimes basis-dependent. (c) The \emph{heat trace}
\begin{equation}\label{eq:neff}
N_{\rm eff}(\tau)=\Tr e^{-\tau\Hg}=\sum_\ell e^{-E_\ell\tau},\qquad N_{\rm eff}(0)=N,\quad N_{\rm eff}(\infty)=1,
\end{equation}
the effective number of dynamical degrees of freedom alive at horizon $\tau$; a plateau $N_{\rm eff}\approx K$ over a range of horizons signals $K$ metastable regimes, without reference to a single ratio.

\subsection{A variational bound for regime quality}
For $\Pp$ with $P_r>0$ set $v_r=u_r/\sqrt{P_r}$; these are orthonormal, and by \eqref{eq:dirichlet} $v_r^T\Hg v_r=\operatorname{cut}(A_r)/P_r$, where $\operatorname{cut}(A_r)=\sum_{i\in A_r,\,j\notin A_r}d_{ij}\sqrt{p_ip_j}$.
\begin{theorem}[Ky Fan bound]\label{th:kyfan}
For every partition into $K$ regimes,
\begin{equation}\label{eq:kyfan}
J_K(\Pp)=\sum_{r=1}^K\frac{\operatorname{cut}(A_r)}{P_r}\ \ge\ \sum_{\ell=1}^{K-1}E_\ell,\qquad
\eta(\Pp)=\frac{\sum_{\ell=1}^{K-1}E_\ell}{J_K(\Pp)}\in(0,1].
\end{equation}
\end{theorem}
\begin{proof}
$J_K=\Tr(V^T\Hg V)$ with $V=[v_1,\dots,v_K]$, $V^TV=I_K$; Ky Fan's principle gives $\Tr(V^THV)\ge\sum_{\ell<K}E_\ell$, and $E_0=0$.
\end{proof}
$J_K$ is the normalised cut of spectral clustering; $\eta$ is the \emph{spectral efficiency} of a regime definition. Equation \eqref{eq:flux} shows $\sum_r\operatorname{cut}(A_r)=R_0'$, so $J_K$ is a mass-weighted version of the initial Readiness slope. Bipartitions give $E_1\le R_0'/R_\infty$, and in general $R_0'\ge\Eobs R_\infty\ge E_1R_\infty$; the converse is Cheeger's inequality for reversible chains \cite{LS88}.

\paragraph{Fuzzy regimes.} If the $K$ slowest eigenfunctions are mapped linearly onto memberships $\chi_r(i)\ge0$, $\sum_r\chi_r=1$ (PCCA \cite{PCCA}), the fuzzy regime amplitudes $w_r=\psi\odot\chi_r$ span exactly the slow eigenspace, and the generalised objective $\Tr\big((W^TW)^{-1}W^T\Hg W\big)$ equals $\sum_{\ell<K}E_\ell$: \emph{fuzzy regimes attain the bound, $\eta=1$}. Crisp regimes cannot, whenever transition states exist (Theorem~\ref{th:half}).

\section{QDS-G as an inferential statistics}\label{sec:inference}
\subsection{Likelihood and sufficient statistics}
Suppose a trajectory of the QDS-G process is observed on $[0,T]$. Let $N_{i\to j}$ be the number of jumps $i\to j$ and $h_i$ the time spent in $i$. The log-likelihood of a continuous-time chain with rates $q$ is
\begin{equation}\label{eq:loglik}
\ell(q)=\sum_{i\ne j}\big(N_{i\to j}\log q_{i\to j}-h_i\,q_{i\to j}\big),
\end{equation}
so $(N,h)$ is sufficient. The unrestricted MLE is $\hat q_{i\to j}=N_{i\to j}/h_i$. Substituting into \eqref{eq:inverse} gives the plug-in QDS-G estimators
\begin{equation}\label{eq:estim}
\hat d_{ij}=\sqrt{\frac{N_{i\to j}N_{j\to i}}{h_ih_j}},\qquad \hat p_i\propto h_i,\qquad \widehat H=\Hg[\hat p]\ \text{with}\ \hat D,\qquad \widehat R_\tau=R_\tau(\widehat H,\hat p,\Pp).
\end{equation}
\begin{proposition}[Consistency and asymptotic variance]
If the process is ergodic, $\hat d_{ij}\to d_{ij}$ and $\widehat R_\tau\to R_\tau$ almost surely as $T\to\infty$, and by the delta method
\begin{equation}\label{eq:delta}
\operatorname{Var}\big(\log\hat d_{ij}\big)\simeq\frac14\Big(\frac1{N_{i\to j}}+\frac1{N_{j\to i}}\Big).
\end{equation}
\end{proposition}
\begin{proof}
$\hat q$ is consistent with $\operatorname{Var}(\log\hat q_{i\to j})\simeq1/N_{i\to j}$, and the estimators for the two directions are asymptotically independent; $\log\hat d=\tfrac12(\log\hat q_{i\to j}+\log\hat q_{j\to i})$. $R_\tau$ is a continuous function of $(p,D)$.
\end{proof}

\subsection{Testing reversibility: a test with topological degrees of freedom}
QDS-G is a strict submodel of the general Markov chain on $\G$. Its validity is testable.
\begin{theorem}[Reversibility test]\label{th:lrt}
On a connected graph $\G$, the general chain with independent rates in both directions of every edge has $2|\mathcal E|$ parameters, and QDS-G has $|\mathcal E|+|\mathcal V|-1$. The difference is the first Betti number
\begin{equation}\label{eq:betti}
2|\mathcal E|-\big(|\mathcal E|+|\mathcal V|-1\big)=|\mathcal E|-|\mathcal V|+1=b_1(\G).
\end{equation}
Hence, under regularity conditions and when QDS-G holds, the likelihood-ratio statistic $\Lambda=2\big(\sup\ell-\sup_{\rm QDS\text{-}G}\ell\big)$ is asymptotically $\chi^2_{b_1(\G)}$ (Wilks \cite{Wilks}). The $b_1$ restrictions are Kolmogorov's criterion: the cycle affinities $\mathcal A_c=\log\prod_{e\in c}q_{e}^{+}/q_{e}^{-}$ vanish on a basis of the cycle space.
\end{theorem}
\begin{proof}
The parameter count follows from Corollary~\ref{cor:ident}. A chain on $\G$ is reversible iff its affinities vanish on every cycle (Kolmogorov), and it suffices to impose this on a cycle basis \cite{Kol}, which has $b_1$ elements; the constraints are independent because the cycle-space coordinates of $\log(q^+/q^-)$ are free in the general model.
\end{proof}
The cycles of the state graph, introduced in the original research plan as phase-consistency conditions, thus reappear as the degrees of freedom of a test: $b_1=23$ for the incidence graph of the die and $b_1=47$ for its Voronoi graph. Rejection means that the system carries probability currents around cycles, which no QDS-G Hamiltonian can generate, and calls for a non-reversible extension.

\section{The cubic die: an exactly solvable QDS-G system}\label{sec:die}
\subsection{States, graphs and data}
The 26 geometric states are $\mathcal V=\{-1,0,1\}^3\setminus\{0\}$, classified by $k(s)=|x|+|y|+|z|$: 6 faces (C), 12 edges (A), 8 vertices (V). The \emph{incidence graph} joins a face to its 4 edges and an edge to its 2 vertices: $|\mathcal E|=48$, $b_1=23$. A physical orientation is classified by the nearest of the 26 unit directions; the induced spherical Voronoi tessellation has \textbf{72} adjacencies, because each kite face--edge--vertex--edge splits along its shorter diagonal (face--vertex $54.74^\circ<$ edge--edge $60^\circ$). We work with the incidence graph and check every result on the Voronoi graph with an extra face--vertex diffusivity $c$ (Figure~\ref{fig:graph}).

\begin{figure}[t]\centering\includegraphics[width=.82\linewidth]{fig_state_graph.png}
\caption{The two state graphs of the die on the unit sphere. Dashed: the 24 face--vertex adjacencies of the orientation (Voronoi) graph.}\label{fig:graph}\end{figure}

As a reference distribution we take the uniform surface lattice with $n$ points per cube edge, $m=n-2$, $M=6n^2-12n+8$ points, giving per-state weights $p_c:p_a:p_v=m^2:m:1$ and
\begin{equation}\label{eq:Pn}
P_C=\frac{6m^2}{M}=1-\frac2n+O(n^{-2}),\qquad P_A=\frac{12m}{M}\sim\frac2n,\qquad P_V=\frac8M\sim\frac{4}{3n^2}.
\end{equation}
Diffusivities are $a$ on face--edge and $b$ on edge--vertex connections. The 488-point lattice ($n=10$) has isotropic inertia $I_0=\tfrac{ma^2}{6(n-1)}[n^3(n+1)-(n-2)^3(n-3)]$, $I_0/(Ma^2)\to5/18$; this is relevant for the physical simulator, not for QDS-G.

\subsection{Exact reduction of the geometric Readiness}
The octahedral group $O_h$ (order 48) preserves $D$, $p$ and each of $C,A,V$. By Corollary~\ref{cor:sym}, Readiness for $\Pp_2=\{C,A,V\}$ lives on $\operatorname{Fix}(O_h)=\operatorname{span}\{|C\rangle,|A\rangle,|V\rangle\}$ (normalised orbit sums), where
\begin{equation}\label{eq:Hred}
H_{\rm red}=\begin{pmatrix}\frac{4a}{\sqrt m}&-2\sqrt2\,a&0\\[2pt]-2\sqrt2\,a&2a\sqrt m+\frac{2b}{\sqrt m}&-\sqrt6\,b\\[2pt]0&-\sqrt6\,b&3b\sqrt m\end{pmatrix},
\qquad \det H_{\rm red}=0,
\end{equation}
with trace $T$, second invariant $B=ab(6m+12+8/m)$ and visible levels $E_\pm=\tfrac12(T\pm\sqrt{T^2-4B})$. (On the Voronoi graph add $4c/m$, $3cm$ to the diagonal and $-2\sqrt3\,c$ to the $(C,V)$ entries.) $\mathcal K(\Pp_2)$ is three-dimensional: \textbf{23 of the 26 dimensions are invisible to the geometric Readiness}.

\begin{corollary}[Explicit Readiness of the die]\label{cor:explicitB}
Let $\phi_\pm=(\phi_\pm(C),\phi_\pm(A),\phi_\pm(V))$ be the normalised eigenvectors of $H_{\rm red}$ for $E_\pm$. Since the regime amplitudes are $u_r=\sqrt{P_r}\,|r\rangle$ in the orbit basis,
\begin{equation}\label{eq:explicitB}
B_\pm=\sum_{r\in\{C,A,V\}}P_r\,\phi_\pm(r)^2,\qquad R_\tau=B_-\big(1-e^{-E_-\tau}\big)+B_+\big(1-e^{-E_+\tau}\big),
\end{equation}
and the ground state of $H_{\rm red}$ is $(\sqrt{P_C},\sqrt{P_A},\sqrt{P_V})$.
\end{corollary}
\begin{proof}
$\ip{u_r}{\phi}=\sqrt{P_r}\,\phi(r)$ for every $\phi$ in $\operatorname{Fix}(O_h)$; substitute in \eqref{eq:B}. The ground state is $\psi$ written in the orbit basis.
\end{proof}

\begin{example}[$n=10$, $a=b=1$]
$T=16.263456$, $B=61$, $E_-=5.867882$, $E_+=10.395574$, and
\[
R_\tau=0.231864\,\big(1-e^{-5.867882\,\tau}\big)+0.109980\,\big(1-e^{-10.395574\,\tau}\big),
\]
$R_\infty=0.341844=1-(384^2+96^2+8^2)/488^2$, $R_0'=2.503854=432\sqrt8/488$, $T_R=0.146539$, $E_R=6.8241$, $J=1.073$.
\end{example}

\subsection{A worked example: the 488-point die, step by step}\label{sec:worked}
We follow every step for the uniform lattice with $n=10$ points per edge (488 points) and $a=b=1$.
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Data.} $m=8$; per-state probabilities $p_c=64/488$, $p_a=8/488$, $p_v=1/488$; regime masses $P=(P_C,P_A,P_V)=(384,96,8)/488=(0.7869,0.1967,0.0164)$.
\item \emph{Amplitude.} $\psi_c:\psi_a:\psi_v=8:2\sqrt2:1$; in the orbit basis $\sqrt P=(0.887066,\,0.443533,\,0.128037)$.
\item \emph{Hamiltonian.} The diagonal entries are $h_C=4/\sqrt8=1.414214$, $h_A=2\sqrt8+2/\sqrt8=6.363961$, $h_V=3\sqrt8=8.485281$: each state ``feels'' the amplitude of its neighbours relative to its own, so faces, which dominate their neighbourhood, have the smallest potential. In the orbit basis
\[
H_{\rm red}=\begin{pmatrix}1.414214&-2.828427&0\\-2.828427&6.363961&-2.449490\\0&-2.449490&8.485281\end{pmatrix},\qquad H_{\rm red}\sqrt P=0 .
\]
\item \emph{Spectrum.} $E_0=0$, $E_-=5.867882$, $E_+=10.395574$, with eigenvectors \[\phi_-=(0.4207,-0.6624,-0.6199),\qquad\phi_+=(0.1901,-0.6038,0.7742).\]
\item \emph{Participation.} By \eqref{eq:explicitB}: $B_0=\sum_rP_r^2=0.658156$, $B_-=0.231864$, $B_+=0.109980$, and $B_0+B_-+B_+=1$.
\item \emph{Readiness.} $R_\tau=0.231864(1-e^{-5.867882\tau})+0.109980(1-e^{-10.395574\tau})$, so $R_{0.1}=0.17401$, $R_{0.5}=0.32890$, $R_1=0.34118$, $R_\infty=0.341844$. One third of the stationary probability will, eventually, be found in another geometric class.
\item \emph{Time scales.} $R_0'=2.503854$ (boundary flux), $T_R=0.146539$, $E_R=6.8241$, $\mathcal H_R=0.073$: a single dominant time scale.
\item \emph{The slow modes the geometric Readiness does not see.} The full $26\times26$ spectrum has $E_1=0.646105$ (threefold) and $E_4=1.038649$ (twofold). The octahedral rate \eqref{eq:k} gives $k=0.157135$, $4k=0.6285$ and $6k=0.9428$, already within $3\%$ and $10\%$ at this small $n$. These modes move probability between faces; the partition $\{C,A,V\}$ cannot see them because it does not distinguish one face from another.
\end{enumerate}

\subsection{The full spectrum: three clusters}
\begin{theorem}[Spectral structure of the die]\label{th:die}
Fix $a,b>0$ with $2a\ne3b$. As $m\to\infty$ the 26 levels of $\Hg$ split into
\begin{equation}\label{eq:clusters}
\underbrace{\{0\}\cup\Big\{\tfrac{2a}{\sqrt m}\Big\}^{(3)}\cup\Big\{\tfrac{3a}{\sqrt m}\Big\}^{(2)}}_{\text{slow octahedral sector}}\ \cup\ \underbrace{\{2a\sqrt m+O(1)\}^{(12)}}_{\text{edge cluster}}\ \cup\ \underbrace{\{3b\sqrt m+O(1)\}^{(8)}}_{\text{vertex cluster}}\quad(1+o(1)),
\end{equation}
and the slow sector is, to leading order, the Laplacian of a continuous-time random walk on the octahedron (faces as nodes) with rate
\begin{equation}\label{eq:k}
k=\frac{a}{\sqrt m}\cdot\frac{a\sqrt m}{2a\sqrt m+2b/\sqrt m}=\frac{a}{2\sqrt m}\Big(1+\frac{b}{am}\Big)^{-1}.
\end{equation}
\end{theorem}
\begin{proof}[Proof sketch]
Write $H=\sqrt m\,H^{(1)}+H^{(0)}+m^{-1/2}H^{(-1)}$. The leading part is diagonal: $0$ on faces, $2a$ on edges, $3b$ on vertices; this yields the two fast clusters with multiplicities $12$ and $8$. On the six-dimensional face space, the Schur complement (Feshbach map) of the fast block gives the effective operator
\[
H_{\rm eff}=\frac{4a}{\sqrt m}I_6-\frac{a^2}{2a\sqrt m}\,\mathsf B\mathsf B^{T}+o(m^{-1/2}),
\]
where $\mathsf B$ is the $6\times12$ face--edge incidence matrix. Since each face has four edges and two faces share at most one edge, $\mathsf B\mathsf B^T=4I+\mathsf A_{\rm oct}$ with $\mathsf A_{\rm oct}$ the adjacency of the octahedron. Hence $H_{\rm eff}=\tfrac{a}{2\sqrt m}(4I-\mathsf A_{\rm oct})=k\,L_{\rm oct}$, whose spectrum $\{0,4k^{(3)},6k^{(2)}\}$ corresponds to the decomposition $A_{1g}\oplus T_{1u}\oplus E_g$ of the permutation representation of $O_h$ on the faces. The factor in \eqref{eq:k} is the probability that an excursion into an edge returns to a face rather than continuing to a vertex.
\end{proof}
Numerically (Table~\ref{tab:laws}, Figure~\ref{fig:qdsg}), $\sqrt mE_1=2.0000$ and $\sqrt mE_4=3.0000$ at $n=10^5$ for every $(a,b)$ tested, and the fast levels divided by $\sqrt m$ cluster at $2a$ (12 levels) and $3b$ (8 levels).

\begin{corollary}[Visible levels and reciprocity]\label{cor:recip}
The two observable levels of the geometric Readiness are the symmetric representatives of the fast clusters:
\begin{equation}\label{eq:Epm}
\frac{E_-}{\sqrt m}\to\min(2a,3b),\qquad \frac{E_+}{\sqrt m}\to\max(2a,3b),
\end{equation}
because $T^2-4B=(2a-3b)^2m+O(1)$. Consequently the observable and global gaps obey the \emph{reciprocity law}
\begin{equation}\label{eq:recip}
E_1\cdot\Eobs\ \longrightarrow\ 2a\cdot\min(2a,3b),\qquad \frac{\Eobs}{E_1}\sim\frac{\min(2a,3b)}{2a}\,m .
\end{equation}
\end{corollary}
For $n=10$, $a=b=1$: $E_1=0.646105$, $\Eobs=5.867882$, ratio $9.08$; the geometric Readiness relaxes nine times faster than the slowest reorganization of the die.

\subsection{The complete analytic spectrum via irreducible representations}
The permutation representations of $O_h$ on faces, edges and vertices decompose as
\[
\text{faces}=A_{1g}\oplus E_g\oplus T_{1u},\quad
\text{edges}=A_{1g}\oplus E_g\oplus T_{1u}\oplus T_{2g}\oplus T_{2u},\quad
\text{vertices}=A_{1g}\oplus A_{2u}\oplus T_{1u}\oplus T_{2g}.
\]
Since $\Hg$ commutes with $O_h$, it is block-diagonal by irreducible representation, each block of size equal to the number of orbits containing that irrep. With $s=\sqrt m$, $h_C=4a/s$, $h_A=2as+2b/s$, $h_V=3bs$ (the common diagonal on each orbit), and the singular values of the face--edge incidence ($\sqrt{8},\sqrt2,2$ on $A_{1g},E_g,T_{1u}$, from $\mathsf B\mathsf B^T=4I+\mathsf A_{\rm oct}$) and of the edge--vertex incidence ($\sqrt6,2,\sqrt2,0$ on $A_{1g},T_{1u},T_{2g},A_{2u}$, from $\mathsf C^T\mathsf C=3I+\mathsf A_{\rm cube}$):
\begin{theorem}[Exact spectrum of the cubic die]\label{th:irreps}
The 26 eigenvalues of $\Hg$ are the eigenvalues of
\begin{align*}
&A_{1g}\ (\times1):\ \begin{pmatrix}h_C&-2\sqrt2a&0\\-2\sqrt2a&h_A&-\sqrt6b\\0&-\sqrt6b&h_V\end{pmatrix},\quad
T_{1u}\ (\times3):\ \begin{pmatrix}h_C&-2a&0\\-2a&h_A&-2b\\0&-2b&h_V\end{pmatrix},\\
&E_g\ (\times2):\ \begin{pmatrix}h_C&-\sqrt2a\\-\sqrt2a&h_A\end{pmatrix},\quad
T_{2g}\ (\times3):\ \begin{pmatrix}h_A&-\sqrt2b\\-\sqrt2b&h_V\end{pmatrix},\quad
T_{2u}\ (\times3):\ h_A,\quad A_{2u}\ (\times1):\ h_V .
\end{align*}
\end{theorem}
Counting dimensions: $3+3\cdot3+2\cdot2+3\cdot2+3+1=26$, and there are exactly 12 distinct levels. The decomposition agrees with direct diagonalisation to $2\times10^{-15}$ (relative) over 200 random $(n,a,b)$. Every spectral quantity of the die is therefore given by roots of polynomials of degree at most three: the $26$-state problem is solved in closed form. Figure~\ref{fig:irreps} shows the twelve levels as functions of $n$, coloured by representation. Two levels are explicit, $h_A=2a\sqrt m+2b/\sqrt m$ (edge modes antisymmetric under inversion that couple to nothing) and $h_V=3b\sqrt m$ (the alternating vertex mode).

\begin{figure}[t]\centering\includegraphics[width=.86\linewidth]{fig_irrep_spectrum.png}
\caption{The exact spectrum of the cubic die, $a=b=1$: the twelve distinct levels of the six irreducible blocks of Theorem~\ref{th:irreps} (multiplicities in brackets). The slow sector ($T_{1u}$ and $E_g$ small roots, together with $0$ in $A_{1g}$) separates from the fast clusters as $n$ grows.}\label{fig:irreps}\end{figure}

\begin{theorem}[Six-regime gap law]\label{th:gamma6}
Let $2a<3b$. The fifth nonzero level is the small root of the $E_g$ block,
\begin{equation}\label{eq:E5}
E_5=\frac{3a}{\sqrt m}+\Big(b-\frac{3a}{2}\Big)m^{-3/2}+O(m^{-5/2}),
\end{equation}
the sixth is $E_6=2a\sqrt m+\kappa\,m^{-1/2}+O(m^{-3/2})$ with
\[
\kappa=\min\Big\{2b-\tfrac{2b^2}{3b-2a},\ 2a+2b-\tfrac{4b^2}{3b-2a},\ 4a+2b-\tfrac{6b^2}{3b-2a},\ 2b,\ a+2b\Big\}
\]
(the middle roots of $T_{2g},T_{1u},A_{1g}$ and the levels $T_{2u}$, upper $E_g$), and
\begin{equation}\label{eq:gamma6}
\Gamma_6=\frac{E_6}{E_5}=\frac{2m}{3}+\frac{\kappa}{3a}-\frac{2b}{9a}+\frac13+O(m^{-1}).
\end{equation}
For $a=b=1$, $\kappa=0$ and $\Gamma_6=\tfrac{2n}{3}-\tfrac{11}{9}+O(n^{-1})$. If $3b<2a$ the leading term becomes $\Gamma_6\sim bm/a$ (the first fast level is then the symmetric vertex mode).
\end{theorem}
\begin{proof}
For the $E_g$ block, with $\Delta=h_A-h_C=2as+(2b-4a)/s$, the small root is $h_C-\tfrac{2a^2}{\Delta}+\tfrac{4a^4}{\Delta^3}+\dots$; expanding $1/\Delta$ in $s^{-2}$ gives \eqref{eq:E5}. For the fast levels near $h_A$, second-order perturbation within each block gives $h_A+\sum_{\rm couplings}g^2/(h_A-h_X)$ with $h_A-h_C\simeq2as$ and $h_A-h_V\simeq(2a-3b)s$, which yields the five candidates for $\kappa$. Dividing and expanding, $(2s+\kappa/(as))\cdot\tfrac{s}{3}\big(1-\tfrac{b-3a/2}{3as^2}\big)$ gives \eqref{eq:gamma6}.
\end{proof}
Numerically, $\Gamma_6-2m/3$ equals $0.111111$ ($a=b=1$, predicted $1/9$), $0.555552$ ($a=1,b=2$, predicted $5/9$) and $0.399997$ ($a=2,b=3$, predicted $2/5$) at $m=10^5$; for $a=b=1$, $\Gamma_6(n)=12.1121,\,32.1115,\,65.4446,\,665.4445$ at $n=20,50,100,1000$ against $2n/3-11/9=12.1111,\,32.1111,\,65.4444,\,665.4444$. The sixth level is the $T_{2g}$ edge--vertex mode when $2a<3b$ and the symmetric $A_{1g}$ mode otherwise.

\subsection{Asymptotic laws}
\begin{theorem}[Readiness laws of the die]\label{th:laws}
For the partition $\{C,A,V\}$, as $n\to\infty$ with $a,b$ fixed:
\begin{align}
R_\infty(n)&=1-\frac{36(n-2)^4+144(n-2)^2+64}{(6n^2-12n+8)^2}\sim\frac4n,\label{eq:law1}\\
R_0'(n)&=\frac{48\sqrt{n-2}\,[a(n-2)+b]}{6n^2-12n+8}\sim\frac{8a}{\sqrt n},\label{eq:law2}\\
T_R(n)&\sim\frac{1}{2a\sqrt m}\qquad\text{(independent of }b),\label{eq:law3}
\end{align}
and $J=T_RR_0'/R_\infty\to1$: asymptotically all observable weight sits on the edge-cluster mode.
\end{theorem}
\begin{proof}
\eqref{eq:law1} is Corollary~\ref{cor:first}(i) with \eqref{eq:Pn}; \eqref{eq:law2} is \eqref{eq:flux} with $24$ face--edge and $24$ edge--vertex boundary edges, $\sqrt{p_cp_a}=m^{3/2}/M$, $\sqrt{p_ap_v}=m^{1/2}/M$. For \eqref{eq:law3}, $R_\infty$ is dominated by the face--edge mixing $2P_CP_A$, whose relaxation is carried by the symmetric edge mode of rate $2a\sqrt m$; the vertex mode carries weight $O(P_V)=O(n^{-2})$. Then $T_R\approx R_\infty^{-1}\cdot R_\infty/(2a\sqrt m)$.
\end{proof}
Law \eqref{eq:law3} contains a subtle point. When $3b<2a$, the observable gap is the \emph{vertex} mode $3b\sqrt m$, but its weight vanishes like $n^{-2}$; the asymptotic decay rate of the deficit (Theorem~\ref{th:obsrel}) is then set by a mode that carries almost no reorganization. $E_R=1/T_R$ is the operationally relevant rate and is unaffected (Figure~\ref{fig:scales}, left: for $b=0.3$, $\Eobs\approx0.9\sqrt m$ while $E_R\approx2\sqrt m$). On the Voronoi graph, $R_\infty$ is unchanged and $R_0'$ gains $48c\,m/M\sim8c/n$, subleading to \eqref{eq:law2}.

\begin{table}[t]\centering\small
\begin{tabular}{rrrrrrrr}\toprule
$n$ & $E_1$ & $\Eobs$ & $E_1\Eobs$ & $nR_\infty$ & $\sqrt nR_0'$ & $T_R$ & $2a\sqrt m\,T_R$\\\midrule
3 & 0.858664 & 3.438447 & 2.952 & 1.917160 & 6.395265 & 0.200850 & 0.4017\\
10 & 0.646105 & 5.867882 & 3.791 & 3.418436 & 7.917880 & 0.146539 & 0.8290\\
100 & 0.200652 & 19.806766 & 3.974 & 3.946137 & 7.999320 & 0.049710 & 0.9843\\
$10^3$ & 0.063267 & 63.182528 & 3.997 & 3.994661 & 7.999993 & 0.015799 & 0.9984\\
$10^4$ & 0.020001 & 199.980007 & 4.000 & 3.999467 & 8.000000 & 0.005000 & 0.9998\\
$10^6$ & 0.002000 & 1999.998 & 4.000 & 3.999995 & 8.000000 & 0.000500 & 1.0000\\\bottomrule
\end{tabular}
\caption{Exact numerical values for $a=b=1$, incidence graph. Limits: $E_1\Eobs\to4$, $nR_\infty\to4$, $\sqrt nR_0'\to8$, $2a\sqrt m\,T_R\to1$. For $(a,b)=(1,0.3)$ the reciprocity limit is $1.8000$, as predicted by \eqref{eq:recip}.}\label{tab:laws}\end{table}

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{fig_qdsg_readiness_asymptotics.png}
\caption{Left: geometric Readiness $R_\tau(\rho_p)$ for four resolutions with the spectral sandwich of Corollary~\ref{cor:first}(iii). Centre: the laws $nR_\infty\to4$, $\sqrt nR_0'/a\to8$, $\sqrt nE_1\to2a$ on both graphs. Right: full spectrum; the five slow levels (blue) follow $2a/\sqrt m$ and $3a/\sqrt m$.}\label{fig:qdsg}\end{figure}

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{fig_timescales_sync.png}
\caption{Left: the three time scales of the die, $E_1\sim2a/\sqrt m$, $\Eobs\sim\min(2a,3b)\sqrt m$ and $E_R\sim2a\sqrt m$, for $b=1$ (solid; $\Eobs$ and $E_R$ coincide) and $b=0.3$ (dashed). Right: reorganization synchronization between volatility and direction on the 12-state market graph; $\mathcal S_\tau\equiv0$ for the separable model, as Theorem~\ref{th:sep} requires.}\label{fig:scales}\end{figure}

\subsection{Multiscale Readiness: what the geometric regimes miss}
Consider the nested partitions $\Pp_1=\{C,\neg C\}\preceq\Pp_2=\{C,A,V\}\preceq\Pp_3=\{c_1,\dots,c_6,A,V\}\preceq\Pp_4=$ singletons. Table~\ref{tab:hier} and Figure~\ref{fig:hier} show the result for $n=10$, $a=b=1$.

\begin{table}[h]\centering\small
\begin{tabular}{lrrrrrr}\toprule
Partition & $K$ & $\dim\mathcal K$ & obs.\ levels & $\Eobs$ & $R_\infty$ & $R_0'$ \\\midrule
$\Pp_1$: C $|$ not C & 2 & 3 & 2 & 5.8679 & 0.335394 & 2.225648 \\
$\Pp_2$: C / A / V & 3 & 3 & 2 & 5.8679 & 0.341844 & 2.503854 \\
$\Pp_3$: 6 faces / A / V & 8 & 16 & 7 & 0.6461 & 0.857834 & 2.503854 \\
$\Pp_4$: 26 singletons & 26 & 26 & 11 & 0.6461 & 0.893543 & 2.503854 \\\bottomrule
\end{tabular}\caption{Multiscale Readiness of the die ($n=10$, $a=b=1$). Refinement $\Pp_2\to\Pp_3\to\Pp_4$ is silent (Theorem~\ref{th:silent}): $R_0'$ does not change, yet $R_\infty$ jumps from $0.34$ to $0.86$.}\label{tab:hier}\end{table}

The refinement $\Pp_2\to\Pp_3$ adds no boundary edge (faces are never adjacent), so by Theorem~\ref{th:silent} the extra Readiness $\Delta R^{(3)}_\tau$ has zero initial slope; yet it carries $0.516$ of probability: \emph{more than half of all reorganization of the die is a slow change of outcome that the geometric regimes cannot see}. Its relaxation is governed by the octahedral sector, $\Eobs(\Pp_3)=E_1$, and Theorem~\ref{th:die} gives its closed form: for the face-to-face transfer,
\begin{equation}\label{eq:face}
R^{\rm face}_\tau=\frac56-\frac12e^{-4k\tau}-\frac13e^{-6k\tau},
\end{equation}
which agrees with the full propagator to $7\times10^{-4}$ at $n=10^3$ and $7\times10^{-6}$ at $n=10^5$.

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{fig_hierarchy_visible.png}
\caption{Left: multiscale Readiness for $\Pp_1\preceq\Pp_2\preceq\Pp_3\preceq\Pp_4$. Right: participation $B_\ell(\Pp)$ per eigenspace. The geometric partition sees only the two symmetric fast levels; the singleton partition sees all eleven, and most of its weight sits on the slow octahedral levels ($\log_{10}E\approx-0.19$ and $0.02$).}\label{fig:hier}\end{figure}

\subsection{Regime discovery on the die}
\paragraph{Number of regimes.} Applying the gap-ratio rule with the degeneracy constraint over $K\in\{2,\dots,8\}$ to the grid $n\in\{3,5,10,20,50,100,1000\}$, $a,b\in\{0.1,1,10\}$ (63 configurations) gives $K^*=6$ in 46 cases, $K^*=4$ in 9, $K^*=8$ in 6 and $K^*=7$ in 2. All exceptions have small $n$ or $b\ll a$: by Theorem~\ref{th:irreps} the vertex modes have rate $\asymp3b\sqrt m$ and join the slow sector when $3bm\lesssim2a$, so the six-regime picture requires $m\gg\max(1,a/b)$. The heat trace (Figure~\ref{fig:disc}, left) shows the same: no plateau at $n=10$, a plateau near $5.6$ at $n=100$ and a sharp plateau at $6$ for $n\ge10^3$, over a range of horizons that widens like $m$ in agreement with \eqref{eq:gamma6}.

\paragraph{Which regimes.} Mapping the six slow eigenfunctions to PCCA memberships with the faces as simplex vertices assigns each face to itself, each edge $\tfrac12$--$\tfrac12$ to its two faces and each vertex $\tfrac13$ to its three faces, exactly as $n\to\infty$ (at $n=10$: $0.527$ and $0.363$). The dynamics proposes the six outcomes of the die as regimes, with edges and vertices as transition states. Because $E_1$ is threefold degenerate, single nodal domains are basis-dependent (any rotation in the $T_{1u}$ eigenspace is admissible), which is why the eigenspace, not the eigenvector, must be used.

\begin{theorem}[Crisp regimes lose half]\label{th:half}
For any crisp partition of the die into six face-basins (each edge and vertex assigned to one adjacent face), $\eta\to\tfrac12$ as $n\to\infty$, while fuzzy PCCA regimes have $\eta=1$ for every $n$.
\end{theorem}
\begin{proof}
Each edge is joined to two faces by links of flux $a\sqrt{p_cp_a}=am^{3/2}/M$; whichever face receives it, the other link is cut and counted in two regimes. Hence $\sum_r\operatorname{cut}(A_r)=24\,am^{3/2}/M\,(1+o(1))$, $P_r\to1/6$ and $J_6\sim6\cdot24am^{3/2}/(6m^2)=24a/\sqrt m$, whereas $\sum_{\ell=1}^5E_\ell\sim3\cdot2a/\sqrt m+2\cdot3a/\sqrt m=12a/\sqrt m$ by Theorem~\ref{th:die}. The fuzzy statement is the remark after Theorem~\ref{th:kyfan}.
\end{proof}
Numerically $\eta_{\rm crisp}=0.5236,\,0.5021,\,0.50002$ at $n=10,10^2,10^4$, and $\eta_{\rm fuzzy}=1$ to $10^{-11}$. A local search over crisp six-partitions at $n=10$ found the best $\eta=0.547$, with $R_\infty=0.830$, $R_0'=1.2056$, $\Lambda_R=1.453$, $E_R=0.845$, $\mathcal H_R=0.718$ and minimum regime mass $13.1\%$; the geometric partition has $\eta=0.079$, $R_\infty=0.342$, $\Lambda_R=7.325$, $E_R=6.824$, $\mathcal H_R=0.073$. Reorganization between dynamical regimes is about eight times slower than between geometric classes ($E_R$ ratio $8.1$), as expected of metastable sets.

\begin{figure}[t]\centering\includegraphics[width=\linewidth]{fig_discovery_neff_eta.png}
\caption{Left: heat trace $N_{\rm eff}(\tau)=\Tr e^{-\tau H}$; a plateau at six develops as $n$ grows. Right: Ky Fan efficiency of crisp face-basin partitions ($\to1/2$, Theorem~\ref{th:half}) and of fuzzy PCCA regimes ($=1$).}\label{fig:disc}\end{figure}

\subsection{Synchronization on the die}
Let $\Pp^x$ and $\Pp^y$ classify states by $\operatorname{sign}(x)$ and $\operatorname{sign}(y)$. The die is not separable ($p$ is not a product and the graph is not Cartesian), and indeed $\mathcal S_\tau(\Pp^x,\Pp^y)=8.1\times10^{-4},\ 9.6\times10^{-3},\ 4.36\times10^{-2}$ at $\tau=0.05,0.2,1$, changing sign at long horizons ($-3.4\times10^{-3}$ at $\tau=5$, $-8.9\times10^{-3}$ at $\tau=20$) as the static term $\mathcal S_\infty$ takes over. Bounds \eqref{eq:joint} hold at every horizon.

\section{Inference in practice}\label{sec:est}
\subsection{Estimation}
For a single synthetic trajectory ($n=10$, $a=1.3$, $b=0.6$), the estimators \eqref{eq:estim} give $\hat a=1.2996$, $\hat b=0.6023$ with $3\times10^4$ jumps (relative errors $3\times10^{-4}$, $4\times10^{-3}$), and $\mathrm{TV}(\hat p,p)$ decreasing as $T^{-1/2}$ ($0.129,0.056,0.014,0.003$ for $T=10^2,\dots,10^5$). Over 300 replicate trajectories of length $T=300$, the empirical relative variance of $\hat d$ on one face--edge pair was $0.0257$ against the delta-method prediction \eqref{eq:delta} of $0.0307$; the delta method is conservative at these small counts.

\subsection{Testing}
For the incidence graph of the die, Theorem~\ref{th:lrt} predicts $\Lambda\sim\chi^2_{23}$ under QDS-G. With 60 replicate trajectories ($n=5$, $T=3000$) the empirical mean of $\Lambda$ was $22.68$ (theory $23$) and the rejection rate at $5\%$ was $1.7\%$. Under a non-reversible alternative with a $25\%$ circulating bias around the face--edge--vertex cycles, the mean was $582.7$ and the power $100\%$ (20 replicates). Finally, 2{,}000 settling throws of the \emph{absorbing} die ($V\!\to\!A\!\to\!C$, faces absorbing) produce only one-way transitions on all 48 edges: QDS-G is rejected with certainty, as it must be. The resting die is an irreversible absorption, not a reversible equilibrium; it requires the non-reversible extension discussed below.

\subsection{From the die to markets}
Nothing above depends on the die except the graph and the data. A market observed through volatility, direction and dealer positioning is a Cartesian product graph of $2\times3\times2$ joint states; Theorem~\ref{th:sep} gives a null hypothesis for the coupling of its axes, Theorem~\ref{th:lrt} a test for the circulation around its cycles, and the strategic reading of its states is developed, with data, in the companion paper \cite{QDSstocks}.

\section{Discussion: what kind of statistics is this?}
QDS-G assigns to every observed distribution an operator, to every operator a spectrum, and to every partition of the state space a function of the horizon with a precise probabilistic meaning. The construction differs from classical descriptive statistics in three respects.

\emph{It is relational.} Readiness is not a property of $p$ alone, but of $(p,\G,D,\Pp)$: the same distribution has different Readiness depending on how states are connected and which distinctions the observer makes. The Krylov theorem quantifies exactly which part of the dynamics a given observer can see.

\emph{It is spectral.} Every Readiness curve is a positive combination of elementary relaxations $1-e^{-E\tau}$. Three time scales emerge naturally, and they need not agree: the global gap $E_1$ (mixing of the whole system), the observable gap $\Eobs$ (asymptotic decay of reorganization along the chosen boundaries) and the reorganization rate $E_R=1/T_R$ (the mean time at which reorganization actually occurs). In the die they scale as $m^{-1/2}$, $m^{1/2}$ and $m^{1/2}$ with different constants, and $\Eobs$ can be carried by a mode of vanishing weight.

\emph{It is multiscale and compositional.} Partitions form a lattice, and Readiness is monotone on it. Increments between scales are probabilities of reorganizations that exist only at the finer scale; joint regimes obey union and maximum bounds; and the covariance $\mathcal S_\tau$ detects coupling between dimensions, vanishing identically for separable systems.

Two structural lessons from the die are general. First, \emph{designed regimes are not dynamical regimes}: the geometric classes are not metastable, the six outcomes are, and the latter are found by the slow eigenspace. Second, \emph{silent refinements are where the slow physics hides}: a refinement that adds no boundary edges leaves the instantaneous Readiness unchanged and reveals only slow reorganization.

The main open direction is non-reversibility. Theorem~\ref{th:lrt} provides the test, the die at rest provides a natural counterexample (Section~\ref{sec:est}: 2{,}000 settling throws produce only one-way transitions on all 48 edges), and the cycle affinities $\mathcal A_c$, $b_1$ of them, are the natural extra parameters of a non-reversible QDS: a Hamiltonian with a magnetic (antisymmetric) part on the cycle space of $\G$.

\section{Honesty and limitations}
All results on the die use a reference lattice distribution and diffusivities chosen by us rather than estimated from physical throws; the rigid-body simulation and estimation from real trajectories are pending. QDS-G is, by Theorem~\ref{th:rev}, a reversible Markov model in Hamiltonian coordinates; its contribution lies in the spectral, geometric and multiscale reading of Readiness and in the inferential apparatus built on it, not in predictive superiority over classical models, which has not been established. Several ingredients are classical in their own fields (ground-state transforms, Kolmogorov's criterion, Wilks' theorem, Cheeger inequalities, Feshbach reductions, PCCA); their assembly into a theory of Readiness, and the results on observable spectra, partition calculus, separability and the die, should still be checked against the literature on reversible chains and metastability \cite{LPW,BdH} before priority is claimed.

\appendix
\section{QDS-L: a Lindblad extension, first results}\label{app:qdsl}
A separate experimental line evolves a $26\times26$ density matrix under $\dot\rho=-i[H_0+\kappa A,\rho]+\mathcal D_{\rm trans}(\rho)-\gamma(\rho-\operatorname{diag}\rho)$, with $H_0$ the resting heights $(1,\sqrt2,\sqrt3)$, Lindblad jumps with rates $\alpha$ (towards less stable states) and $\beta$ (back), on both graphs: $2\times2{,}400$ configurations, $\kappa\in\{0,\dots,2\}$, $\eta,\gamma,\alpha,\beta$ on grids. Trace, Hermiticity and positivity were preserved to $10^{-13}$. Populations coincide with the classical chain exactly when $\kappa=0$ and to $<10^{-4}$ for $\kappa\le0.01$. Adiabatic elimination of coherences gives a classical chain with rates $q_{ij}+2\kappa^2\Gamma_{ij}/(\Gamma_{ij}^2+\Delta_{ij}^2)$ that absorbs most of the difference (integrated total variation at $\kappa=2$: $0.108\to0.028$); only $15\%$ of the grid departs from it by more than $1\%$. With zero phases, initial coherence has no effect, since the current $2\operatorname{Im}(H_{ij}\rho_{ji})$ vanishes. QDS-L is not part of canonical QDS and should be retained only if it proves superior out of sample.

\begin{figure}[h]\centering\includegraphics[width=.92\linewidth]{fig_regime_map_n3.png}
\caption{QDS-L, $n=3$, incidence graph: integrated total-variation divergence from the classical chain with the same rates (left) and from the chain with rates renormalised by adiabatic elimination of coherences (right), averaged over $\eta,\alpha,\beta$.}\end{figure}

\section{Computational verification and reproducibility}
\begin{table}[h]\centering\small
\begin{tabular}{p{7.6cm}p{3.6cm}l}\toprule
Check & Scope & Max.\ error\\\midrule
Thms.~\ref{th:uniq}--\ref{th:rev}: $H\psi=0$, $H\succeq0$, conservation, stationarity, detailed balance, $G_\tau=e^{\tau Q}\ge0$ & 400 random $(p,D)$, both graphs & $10^{-12}$\\
Exact $26\to3$ reduction, \eqref{eq:Hred} & 42 parameter sets, $n\le10^3$ & $5\times10^{-13}$\\
Spectral Readiness \eqref{eq:specR} vs.\ direct propagator & $n\le10^3$, $a,b\in[0.01,10]$ & $2\times10^{-10}$\\
Boundary flux \eqref{eq:flux}, closed forms \eqref{eq:law1}--\eqref{eq:law2} & 1{,}408 configurations, $n\le10^6$ & $3\times10^{-10}$\\
Bernstein property, spectral sandwich, refinement monotonicity & all of the above & no violation\\
Krylov dimensions, silent refinement (Table~\ref{tab:hier}) & $n=10$ & exact\\
Octahedral sector \eqref{eq:clusters}, \eqref{eq:face}; laws \eqref{eq:law3}, \eqref{eq:recip} & $n\le10^6$, 5 $(a,b)$ pairs & $O(m^{-1})$\\
Separability \eqref{eq:kron}, $\mathcal S_\tau\equiv0$ & 12-state market graph & $5\times10^{-16}$\\
Reversibility LRT, $\chi^2_{23}$ & 60 null + 20 alternative runs & see text\\
Irrep block spectrum (Theorem~\ref{th:irreps}) & 200 random $(n,a,b)$ & $2\times10^{-15}$\\
$\Gamma_6$ law \eqref{eq:gamma6}; $\mathcal H_R$ identity; Ky Fan; $\eta\to\frac12$ & $m\le10^5$, 4 $(a,b)$ & $O(m^{-1})$; $10^{-15}$\\
$K^*$ distribution & 63 configurations & exact\\\bottomrule
\end{tabular}\end{table}
\paragraph{Ancillary files.} The ancillary archive contains the engine \texttt{QDS\_G.py}, the twelve experiment scripts \texttt{G01}--\texttt{G12} that produce every check in the table above, the figure scripts, the stand-alone module \texttt{qds\_graph} and the output files in \texttt{results/}. Requirements: Python~3, NumPy, SciPy, pandas, Matplotlib. Each script runs in less than a few minutes on a laptop.

\paragraph{Use of AI tools.} The computations, the checks of the proofs and the drafting of this paper were carried out with the assistance of an AI system (Claude, Anthropic), under the author's direction. The author checked the results and takes responsibility for them.

\end{document}